\documentclass[12pt,a4paper,reqno]{amsart}
\usepackage[a4paper,top=2.6cm,bottom=2.6cm,left=3.35cm,right=3.35cm,heightrounded]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Intrinsic characterization of arithmetic gluing},
 pdfauthor={Lucas Duchet-Annez},pdfsubject={Arithmetic geometry. Research preprint}}
\makeatletter
\def\@settitle{\begin{center}\baselineskip14pt\bfseries
 \uppercasenonmath\@title\@title\end{center}}
\def\@setauthors{\begin{center}\vspace{14pt}\normalsize
 \MakeUppercase{Lucas Duchet-Annez}\end{center}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbf Z}
\newcommand{\Q}{\mathbf Q}
\newcommand{\F}{\mathbf F}

\newcommand{\one}{\mathbf 1}
\newcommand{\et}{\mathrm{\acute et}}

\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\id}{id}

\title[Arithmetic gluing]{Intrinsic characterization\\of arithmetic gluing}
\author{Lucas Duchet-Annez}
\address{ORCID \href{https://orcid.org/0009-0000-3038-308X}{0009-0000-3038-308X}}
\date{}
\begin{document}
\begin{abstract}
Let $S$ be an open arithmetic curve and let $d$ repeat its small
\'etale topos in a finite product. We ask how much of $d^*$ can be
recovered from its values at the closed fibres. Among left exact
subfunctors of the product of these values containing $d^*$ and
agreeing with it on two labels, we determine the largest one.
It agrees with $d^*$ on finitely presented sheaves. A countable
union of closed fibres separates the two functors. We prove that
preserving filtered colimits or lifting epimorphisms recovers $d^*$,
and describe its application to a partition poset. Ideals of sets of
primes give an order embedding into the class of such functors.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

A collision of two arithmetic labels ought to identify their actions on
finite sets. Is this enough to determine what happens to an arbitrary
sheaf? Already on the small \'etale site of the integers there is an
obstruction. A family of sections can be locally admissible at every
closed prime without coming from one arithmetic section.

Here is an example of the phenomenon in its simplest form. At a closed
prime $p$ take a copy of $\Z/2\Z$, extended by zero as a sheaf of
abelian groups. Form the sum of these sheaves over all $p$. On a
quasi-compact \'etale chart each section has finite support. Its
restrictions to the individual closed fibres remember every value,
but the family taking the value one everywhere is missing. Passing to
the product of restrictions introduces this family. One might try to
exclude it by requiring that the product operation preserve the
constant two-element sheaf. We construct an intermediate operation
which passes this test and still contains the missing family.

\subsection{The question}
Let $S=\Spec\Z[1/N]$, with $N$ a positive integer. Put
\[
             E=S_{\et},\qquad R=E^I,\qquad d:E\longrightarrow R
\]
for a finite nonempty set $I$. Products of topoi are over sets.
Write $D=d^*$ and $i_p:(\Spec\F_p)_{\et}\to E$ for the closed
inclusions, where $p\nmid N$. Define
\[
                    P F=\prod_{p\nmid N} i_{p*}i_p^*F .
\]
This product is taken in $E$. In particular the stalk of the product
is not being identified with a product of stalks.

An arithmetic link in this paper means an accessible finite-limit
preserving functor $L:R\to E$ equipped with a factorization
\begin{equation}\label{sandwich}
                  D\longrightarrow L\lhook\joinrel\longrightarrow P D
\end{equation}
of the restriction map. We call it binary if $D2\to L2$ is invertible,
where $2=1\amalg1$. These assumptions specify the class in which
we ask for an intrinsic characterization. In particular having a
faithful family of closed restrictions is an assumption on the link.

\subsection{Results}
Write $u_T$ for the open on which all coordinates avoid a finite set
$T$ of closed primes. For $A\in R$ put
\[
             C A=\mathop{\rm colim}_{T} u_{T*}u_T^* A .
\]
We also use $u_T$ for the open inclusion. There is a unit $A\to CA$.
Define
\begin{equation}\label{maximum}
          L_{\max} A=P D A\times_{P D C A}D C A .
\end{equation}

\begin{theorem}\label{main}
The functor $L_{\max}$ is the largest binary arithmetic link.
Every binary arithmetic link agrees with $D$ on a sheaf whose diagonal
is complemented after deleting finitely many primes in all slots.
In particular it agrees on finitely presented sheaves. For such a link
the following are equivalent.
\begin{enumerate}
\item The canonical map $D\to L$ is an isomorphism.
\item $L$ preserves filtered colimits.
\item $L$ takes epimorphisms to epimorphisms.
\item For every $A$ there is an epimorphism $B\to A$ from a sum of
affine rectangles for which $LB\to LA$ is epic.
\end{enumerate}
There is a countable increasing sequence of finitely presented objects
on whose union $D\to L_{\max}$ is not an isomorphism.
\end{theorem}

The size of the test in (4) matters. The example uses sheaves of sets,
and one can choose the filtered diagram to consist of monomorphisms.
Thus agreement on all finite stages, even with their transition maps,
does not settle the question.

The motivating diagram in \cite{DA} is an arrow $Z\to D A$ at a collision.
Replacing $D$ by $L$ changes the gluing of general sheaves. We will see
that the finite locally constant part does not change. The input
\eqref{sandwich} is explicit. No claim is made that taking all punctured
germs in an arbitrary geometry gives this factorization. The final
sections explain the role of repeated branches and give a reduction
for links with several target strata.

\section{Arithmetic rectangles}

\subsection{The separate site}
A basis of $R$ consists of tuples $X=\boxtimes_i X_i$ of affine
\'etale schemes of finite presentation over $S$. A covering is generated
by \'etale covers in one variable. We use the associated sheaf of a
tuple, denoted by the same letter. A section over the tuple means
a map from that associated sheaf. In particular a tuple with an empty
factor represents the initial object.

The site description follows from the universal property of a product
of topoi. A finite-limit preserving, cover-preserving functor on the
basis is determined by the functors on the individual factors, since
a tuple is a product of tuples having just one nonterminal factor.
Conversely the product of the values of such functors preserves finite
limits and the generating covers. The same description with values in
sets gives points indexed by tuples of geometric points. A stalk there
is a filtered colimit over pointed rectangles. For background on sites,
coherent topoi and their points see \cite{SGA}.

\begin{lemma}\label{rect}
On the rectangle basis one has the following rules.
\begin{enumerate}
\item Filtered colimits of sheaves are computed sectionwise.
\item For every set $M$, sections of the constant sheaf $\underline M$
on $X$ are functions $\prod_i\pi_0(X_i)\to M$.
\item Every rectangle has complemented diagonal. Every coproduct of
rectangles has complemented diagonal.
\end{enumerate}
\end{lemma}
\begin{proof}
A generating cover has a finite subcover by quasi-compactness and
openness of \'etale maps. A sheaf for the separate covers is a sheaf
for the generated topology. The matching conditions for finite covers
are finite limits since the basis admits fibre products. They commute
with filtered colimits. Equivalently a covering sieve contains a finite
tree of elementary covers, since such trees are stable under pullback
and grafting.

The formula for the constant sheaf satisfies descent in each variable
by the description of locally constant functions on a scheme. Covering
each chart by its connected components shows that the constant presheaf
has this sheafification. An affine \'etale chart has open and closed
diagonal, by unramifiedness and separatedness \cite{SP}. Its inverse
image in the product topos has the same property. Intersect the finitely
many coordinate conditions. On a pair of different summands the
diagonal of a coproduct is empty, while on a pair of equal summands
one uses the given complement. These decompositions are disjoint and
stable under pullback.
\end{proof}

\subsection{Closed fibres detect sections}
For an \'etale chart $X$ over $S$ we call a geometric point closed
if its image lies over a closed prime. Such points detect equality
of sections and membership in any subsheaf. Indeed if a section belongs
to the subsheaf at every closed point, take \'etale neighbourhoods
witnessing this. Their images are open. The complement is closed
and, if nonempty, has a closed point, since $X$ is of finite type
over the Jacobson scheme $S$. This is a contradiction. Taking
equalizers proves the equality assertion. A map bijective at all
closed geometric stalks is therefore an isomorphism, by applying
membership to its image and equality to its kernel pair.

\begin{lemma}\label{closed}
For every $F\in E$ the unit $F\to PF$ is monic. For any link
as in \eqref{sandwich} and any geometric point $z$ over $p$ there is
a natural retraction
\[
                        r_z:(LA)_z\to(DA)_z
\]
of the unit on the stalk. In particular the unit is monic for every
$A$ and is an isomorphism on subterminal objects.
\end{lemma}
\begin{proof}
If two sections agree in $PF$, project to the factor of $p$ before
taking the stalk at $z$. The pullback of $i_{p*}$ to the closed fibre
is the identity. Thus they agree at all closed stalks. The same
projection after $L\to PD$ gives $r_z$. For a subterminal $U$ both
$LU$ and $DU$ are subterminal, and the maps both ways on closed
stalks give equality.
\end{proof}

\begin{remark}
This argument uses neither vanishing of the other factors at $z$
nor commutation of an infinite product with inverse image. The
projection at a specified prime suffices. For example, a family
supported away from $p$ need not vanish on any neighbourhood of $p$
if its support is infinite.
\end{remark}

\section{The binary test}

\subsection{Decidable equality}
Recall that an object $X$ of a topos has complemented diagonal if the
subobject $\Delta_X\subset X\times X$ is a summand. In this case it is
the inverse image of the true label along a map
$\chi_X:X\times X\to 2$. In logical terminology equality in $X$ is
decidable. We will use the geometric formulation with the map $\chi_X$.

\begin{proposition}\label{dec}
If $L$ is binary and $X$ has complemented diagonal then
$DX\to LX$ is invertible.
\end{proposition}
\begin{proof}
Let $z$ be closed. For $s\in(LX)_z$ put $t=r_z(s)$. Test equality
of $s$ and the image of $t$ by applying $L\chi_X$. After projection
by $r_z$ the answer is true, by naturality. On $2$ the retraction
is an isomorphism by the binary hypothesis. The answer was therefore
true already in $(L2)_z$. The square defining the diagonal by the
true label is preserved by $L$ and by taking stalks. Thus $s$ is the
image of $t$. Now use Lemma~\ref{closed}.
\end{proof}

The proof in fact only requires retractions natural for the products,
the two labels and the equality map in question. It treats an infinite
constant set and an affine chart with varying fibre size in exactly
the same way.

\begin{corollary}\label{sums}
Every binary link preserves small coproducts.
\end{corollary}
\begin{proof}
For $A=\coprod_{b\in B}A_b$ the tag map $A\to\underline B$ has
fibre $A_b$ over $b$. The target has complemented diagonal, so
$L\underline B=\underline B$. Applying $L$ to the pullback squares
gives the fibres $LA_b$ over the same labels. In a topos an object
over a sum of copies of the terminal object is the sum of its fibres.
For the empty sum one can also apply Lemma~\ref{closed}.
\end{proof}

\subsection{Lifting chart presentations}
Let $B_A$ be the sum of the domains of all maps $X\to A$ with
$X$ a basis rectangle in a fixed small skeleton. The evaluation
$B_A\to A$ is epic, since the rectangles generate. By Lemma~\ref{rect}
and Proposition~\ref{dec}, $DB_A=LB_A$.

\begin{proposition}\label{epi}
For a binary link the following conditions on one object $A$ are
equivalent.
\begin{enumerate}
\item $DA\to LA$ is invertible.
\item $LB_A\to LA$ is epic.
\item There exists an epimorphism $B\to A$ with $B$ of complemented
diagonal such that $LB\to LA$ is epic.
\end{enumerate}
\end{proposition}
\begin{proof}
The first condition implies the second because $D$ preserves epimorphisms.
The second implies the third by the choice of $B_A$. Under the third,
the map $LB\to LA$ factors as
\[
                         LB\simeq DB\to DA\to LA .
\]
Thus the last map is epic. It is also monic by Lemma~\ref{closed}.
\end{proof}

This proves the equivalence of (1), (3) and (4) in Theorem~\ref{main}.
Only one family lifting sections is required for each object. Without
the inclusion into the closed product the same argument could establish
surjectivity but would leave injectivity unresolved.

\section{Generic coefficients}

\subsection{Deletion}
Let $S_T$ be the complement of the finite set $T$. For a rectangle
$X$ put $X_T=\boxtimes_i(X_i\times_S S_T)$. By Lemma~\ref{rect}
one has
\begin{equation}\label{generic}
                   (CA)(X)=\mathop{\rm colim}_T A(X_T).
\end{equation}
Two representatives become equal precisely when their restrictions
agree after a further finite deletion. The coordinate charts $X_i$
are of finite presentation, so all $X_T$ are again basis rectangles.

\begin{lemma}\label{idemp}
The functor $C$ preserves finite limits and filtered colimits. The
two natural maps $CA\to CCA$ agree and are isomorphisms. The unit is
an isomorphism on any constant sheaf.
\end{lemma}
\begin{proof}
Use \eqref{generic} and commutation of filtered colimits with finite
limits of sets. Iteration replaces $T$ by $T\cup T'$ and the diagonal
is cofinal among pairs of finite sets ordered by inclusion.
For the last assertion, a connected nonempty affine \'etale chart is
integral, since it is connected, regular and noetherian. Its image is
open and contains the generic point. Every deletion therefore leaves
it nonempty and integral. The component table in Lemma~\ref{rect} is
unchanged.
\end{proof}

\begin{proposition}\label{genericdec}
For every sheaf $A$ the diagonal of $CA$ is complemented.
\end{proposition}
\begin{proof}
Consider two sections on a rectangle with connected nonempty factors.
If their restrictions agree on any nonempty refining rectangle, they
are equal. To see this, represent the sections after a common deletion
and make another finite deletion witnessing equality on that refinement.
The image of each refining factor is nonempty open in a noetherian
integral curve. Its complement consists of finitely many closed points,
lying over finitely many primes. Delete those primes as well. The
refinement now covers separately in all coordinates, so the two sections
of $A$ agree after this deletion.

Thus on such a rectangle the equalizer of two sections is either the
whole rectangle or empty. Indeed a noninitial subobject receives a
map from a nonempty basis rectangle, and morphisms to the chart can
locally be represented by ordinary chart maps. On arbitrary rectangles
apply this argument to each component tuple. The resulting true and
false labels are preserved under all refinements, hence define the
desired characteristic map.
\end{proof}

\subsection{The largest link}
The map $DA\to L_{\max}A$ is induced by its closed restrictions and
the map from $A$ to $CA$. The projection to $PDA$ is monic by
Lemma~\ref{closed} applied to $DCA$. Both $D$ and $P$ preserve finite
limits. The direct images in $P$ are accessible right adjoints between
locally presentable categories. One may choose a common regular cardinal
large enough for these functors and the small product. See \cite{AR}.
Consequently \eqref{maximum} defines an accessible left exact functor.
For $A=2$ the lower comparison $PDA\to PDCA$ is an isomorphism by
Lemma~\ref{idemp}. Thus $L_{\max}$ is binary.

\begin{proposition}\label{bound}
Every binary arithmetic link admits a unique factorization
$L\hookrightarrow L_{\max}$ over $PD$.
\end{proposition}
\begin{proof}
By Proposition~\ref{genericdec} and the binary test, $DCA\to LCA$
is invertible. Compose $LA\to LCA$ with its inverse. Its composite
to $PDCA$ agrees with the map through $PDA$ by naturality. The
pullback gives the required map, unique since $L_{\max}\to PD$ is
monic. The original inclusion is monic, hence this factorization is
monic as well.
\end{proof}

There is a useful interpretation of the pullback. A section of
$L_{\max}A$ on a chart consists of a family of labels on all closed
fibres together with one section of $DCA$ whose closed restrictions
are the generic images of those labels. The section, if it exists,
is unique. The order of operations is important. One first changes
the coefficient on the separate product site. Deleting primes from
the one chart on which the resulting family is being tested would
lose part of the compatibility condition.

\section{Extension across finitely many primes}

\subsection{Recollement on the base}
Let $j$ be the inclusion of $S_T$ in $S$, and $i$ that of its
closed complement, with the same notation on small \'etale topoi.
We recall the formula
\begin{equation}\label{recol}
 F\simeq j_*j^*F\times_{i_*i^*j_*j^*F} i_*i^*F.
\end{equation}
The comparison map is given by the two restriction units. Applying
$j^*$ gives the identity since the restriction of $i_*$ to the open
is terminal. Applying $i^*$ gives the identity by cancellation of
the first term against the middle one. The two inverse images are
jointly conservative. This also follows by checking geometric stalks
on the two loci. We will apply the formula with the actual germ
$i^*j_*j^*F$. The restriction of an open section to a bad prime
below always means its image in this germ.

\begin{lemma}\label{good}
Let $u=u_T$ be the simultaneous open in $R$. If $B$ has complemented
diagonal on $u$, then $u_!B$ and $u_*B$ have complemented diagonal in
$R$. Here $u_!$ is extension from the slice by forgetting the structure
map to the open.
\end{lemma}
\begin{proof}
Both factors in the square of $u_!B$ have the same unique map to
the subterminal $u$, so that their ordinary product agrees with their
product over $u$. This proves the first assertion by forgetting the
decomposition in the slice. For the second note that $u_*2_u=2$,
including the two distinguished labels, by the component table
argument in Lemma~\ref{idemp}. Apply $u_*$ to the pullback square
defining the diagonal. It preserves finite limits.
\end{proof}

\begin{theorem}\label{bad}
If $B=u^*A$ has complemented diagonal, then $DA\to LA$ is invertible
for every binary link.
\end{theorem}
\begin{proof}
Put $F=DA$ and $F'=Du_*B$. Since $u_!B=A\times u$ and $Lu=Du$
is the open $j$, the unit is an isomorphism on this open by
Lemma~\ref{good} and Proposition~\ref{dec}. We obtain a canonical
map $LA\to j_*j^*F$. The finitely many projections at $p\in T$
give a map $LA\to i_*i^*F$ since the closed topos is the finite
disjoint union of these fibres.

We check compatibility over the middle term of \eqref{recol}. Write
$g:F\to F'$ for the image of the open restriction unit. There is a
canonical map
\[
                        h:F'\to j_*j^*F
\]
since $j^*g$ is invertible. By the lemma $Lu_*B=F'$. The map
$LA\to F'\xrightarrow{h} j_*j^*F$ is the open comparison already
obtained, by adjunction. For each bad prime its image under the
projection to the closed fibre of $F'$ is also the image under $i_p^*g$
of the prescribed label of $F$. This follows by naturality of the
inclusion into $PD$ applied to $A\to u_*B$. Since $hg$ is the open
restriction unit, the two maps from $LA$ agree in the germ.

Formula \eqref{recol} now gives a map $LA\to F$ with the prescribed
labels at all bad primes and with the given restriction on the open.
At primes outside $T$ this restriction already gives the prescribed
labels, as the unit is invertible there. Hence the map followed by
$F\to PF$ is the original inclusion of $LA$. Monicity proves the
claim. In particular we used no commutation of $D$ with $u_*$.
\end{proof}

\subsection{Finite presentations}
Here finite presentation means that the represented Hom functor
preserves filtered colimits. There is no constructibility assumption
on the ambient sheaf.

\begin{lemma}\label{fp}
Every sheaf of $R$ is a filtered colimit of finite colimits of affine
rectangles. Each finitely presented sheaf is a retract of such a
finite colimit. After a finite deletion it becomes finite locally
constant.
\end{lemma}
\begin{proof}
Choose an epimorphism from a sum of rectangles, and cover its kernel
pair by a second sum of rectangles. Refine the second cover so both
projections of each summand land in specified summands of the first.
Indeed the pullbacks of the summands cover, and rectangles generate.
The two arrows exhibit the sheaf as their coequalizer by effectiveness
of the kernel pair. Use finite subsets of the generators and relations,
including both endpoints of every chosen relation. This is a filtered
system with the original coequalizer as colimit. Factoring the identity
of a finitely presented object gives the retract statement. Conversely
each rectangle is finitely presented by Lemma~\ref{rect}, and so is
each finite colimit of them.

For an affine chart over $S$ the generic algebra is finite \'etale.
Each algebra generator satisfies a monic polynomial over $\Q$. Clearing
denominators in its coefficients and in the equalities makes the algebra
finite after a finite deletion. The chart was already \'etale.
After a common deletion in a finite presentation the rectangles are
therefore finite locally constant. Trivialize them simultaneously and
then trivialize the finitely many maps of finite sets on that cover.
Finite colimits are finite locally constant, as are retracts by the
same argument with an idempotent.
\end{proof}

The theorem and lemma prove agreement on all finitely presented
objects. If $L$ preserves filtered colimits, the unit is consequently
invertible everywhere. Conversely $D$ is an inverse image. This proves
all the equivalences in Theorem~\ref{main}.

\section{An infinite obstruction}

\subsection{An increasing family}
Enumerate the closed primes of $S$ as $p_1,p_2,\ldots$ and choose
one coordinate $a\in I$. Write $\pi_a:R\to E$ for projection. In
pointed sets put
\[
 F_n=\prod_{r=1}^n i_{p_r*}2,\qquad
 A_n=\pi_a^*F_n,\qquad
 A=\mathop{\rm colim}_{n\ge1} A_n.
\]
Use the zero label for the new coordinate at every transition.
All maps are monic. One can equivalently do the construction with
abelian groups and forget to sets.

\begin{lemma}
Each $A_n$ is finitely presented. One has $CA=1$, and $DA$ is the
sheaf of finitely supported closed labels on quasi-compact charts.
\end{lemma}
\begin{proof}
On $E$ the pushout of two copies of $1$ along the open complement
of $p$ is $i_{p*}2$. The common map is an isomorphism on the open
and on the closed fibre, proving the assertion by recollement.
The open is affine. Pullback to the chosen coordinate expresses each
factor as a finite colimit of rectangles. Finite products of these
expressions are again finite colimits of rectangles by distributivity.

For $T$ containing the first $n$ primes the restriction of $A_n$ is
terminal. Hence $CA_n=1$, and $C$ preserves the colimit. Finally
$D\pi_a^*=\id$ and the colimit of the $F_n$ is computed on affine
charts by Lemma~\ref{rect}. This is the asserted support condition.
\end{proof}

\begin{proposition}\label{failure}
The inclusion $DA\to L_{\max}A$ is proper, and the canonical chart
epimorphism $B_A\to A$ does not remain epic under $L_{\max}$.
\end{proposition}
\begin{proof}
Put $F=DA$. The calculation $CA=1$ gives $L_{\max}A=PF$.
At $p_r$ the closed restriction of $F$ is $2$, since the restriction
of every other factor is terminal and inverse image commutes with the
colimit. Thus
\[
         F(S)=\bigoplus_{p\nmid N}\Z/2\Z,\qquad
         (PF)(S)=\prod_{p\nmid N}\Z/2\Z
\]
as pointed sets, using the indicated group structures. The family of
ones cannot come from the left side. In fact it has no lift on any
nonempty connected affine \'etale chart since its image
contains all but finitely many primes. The last assertion follows
from Proposition~\ref{epi}.
\end{proof}

This finishes the proof of Theorem~\ref{main}. The example also shows
that replacing finite presentations by countable presentations in
the agreement assertion would give a false statement.

\subsection{Intermediate choices}
There is considerable latitude between the two extremes in
\eqref{sandwich}. For a functorial intermediate example, fix a set
$B$ of closed primes. For a finite subset $T\subset B$ let $v_T$
denote the simultaneous deletion as above and define
\[
 C_B A=\mathop{\rm colim}_{T\subset B,\ T\ {\rm finite}}
                 v_{T*}v_T^*A,\qquad
 L_B A=PDA\times_{PDC_BA} DC_B A .
\]
The same finite-limit and accessibility arguments as before show
that $L_B$ is a binary link. If $B\subset B'$ the map $C_B\to C_{B'}$
induces an inclusion $L_B\subset L_{B'}$. In particular $L_\varnothing=D$.

\begin{proposition}\label{ideals}
If $B\setminus B'$ is infinite then $L_B$ is not contained in $L_{B'}$.
There are continuum many distinct binary links.
\end{proposition}
\begin{proof}
Repeat the preceding construction with primes enumerating
$B\setminus B'$ and call the resulting object $A$. Then $C_B A=1$.
On the other hand $C_{B'} A=A$. To see this first work with a
single factor $\pi_a^* i_{p*}2$. Its sections on a rectangle with
connected nonempty factors are the sections of $i_{p*}2$ on the
$a$-factor. Indeed on a general rectangle the formula takes one copy
for each component tuple of the unused factors. This defines a separate
sheaf, and is the sheafification of the presheaf pulled back by
projection, by splitting those factors into components. Deleting primes
of $B'$ preserves this table since $p\notin B'$ and components survive.
Finite products and filtered colimits preserve the calculation.
Thus $L_{B'}A=DA$ whereas $L_BA=PDA$. Proposition~\ref{failure}
distinguishes them.

For the cardinality assertion identify the closed primes with the
finite binary strings. For each infinite binary sequence take the set
of its finite prefixes. Two distinct sequences give subsets with
finite intersection and infinite differences. The corresponding links
are pairwise incomparable.
\end{proof}

\subsection{Dependence only on the set of primes modulo finite sets}
We now determine the order on this family. Although the generic
coefficient functors can detect deletion of a single prime, the
arithmetic links constructed from them cannot. The distinction comes
from retaining the original closed labels in the pullback.

\begin{lemma}\label{extension}
Let $G\in R$, let $u$ delete a finite set of primes in all slots,
and let $j$ delete them on $S$. The square
\[
\begin{array}{ccc}
 DG &\longrightarrow& D u_*u^*G\\
 \downarrow &&\downarrow\\
 PDG&\longrightarrow& PD u_*u^*G
\end{array}
\]
is cartesian.
\end{lemma}
\begin{proof}
Put $F=DG$, $F'=D u_*u^*G$ and let $q:F\to F'$ be the upper
arrow. It is an isomorphism on $j$. For any test object $Y$ of $E$
take a pair consisting of $t:Y\to F'$ and $b:Y\to PF$ with
$Pq\circ b$ equal to the closed restrictions of $t$. On the open
use $(j^*q)^{-1}j^*t$. On the finite closed complement use the
corresponding projections of $b$. They agree in the germ by applying
the canonical map $F'\to j_*j^*F$ to the given equality at those
primes. Formula \eqref{recol} gives $s:Y\to F$. At the good primes
the projection of $b$ equals the closed label of $s$ because the
projection of $q$ is invertible there. Thus $s$ has closed labels
$b$. The two maps $qs,t$ have the same closed labels as well and
therefore agree. Uniqueness follows from $F\hookrightarrow PF$.
\end{proof}

\begin{lemma}\label{deleteonce}
If $B$ is any set of primes and $T$ is finite, then there is a
natural isomorphism
\[
                 C_{B\cup T}A\simeq u_{T*}u_T^*C_B A
\]
compatible with both units.
\end{lemma}
\begin{proof}
Evaluate on an affine rectangle $X$. On the right we obtain the
filtered colimit of the sets $A(X_{T\cup T'})$, for finite $T'\subset B$.
The subsets $T\cup T'$ are cofinal among the finite subsets of
$B\cup T$. Restriction of sections describes the unit on both sides.
\end{proof}

\begin{theorem}\label{modfinite}
The assignment $B\mapsto L_B$ induces an order embedding of the
power set of the closed primes modulo finite sets into the partially
ordered set of binary links. More precisely,
\[
                 L_B\subset L_{B'}
        \quad\Longleftrightarrow\quad B\setminus B'\text{ is finite}.
\]
\end{theorem}
\begin{proof}
Apply Lemma~\ref{extension} to $G=C_B A$. By
Lemma~\ref{deleteonce} the top right corner becomes $DC_{B\cup T}A$.
Pull back the resulting cartesian square along $PDA\to PDC_BA$.
The two pullbacks are exactly $L_BA$ and $L_{B\cup T}A$ as subobjects
of $PDA$. Hence they are equal. Monotonicity then gives sufficiency
by taking $T=B\setminus B'$ and adjoining it to $B'$. Necessity was
proved in Proposition~\ref{ideals}.
\end{proof}

For example, partition the primes into infinitely many infinite
sets $B_1,B_2,\ldots$. The finite unions of the first $n$ sets give
a strictly increasing sequence of binary links. Each is strictly
smaller than $L_{\max}$. Yet all comparisons between them are
invertible on finitely presented sheaves. In particular that restriction
functor on the category of links does not reflect isomorphisms.

\subsection{The support of extra labels}
One can read the entire order embedding using one test object.
Take $A$ from the beginning of this section with all primes present.
For $b\in (PDA)(S)$ let $\operatorname{supp}(b)$ denote the primes
with nonzero label.

\begin{proposition}\label{support}
As subsets of $\prod_{p\nmid N}\Z/2\Z$ one has
\[
 (L_B A)(S)
 =\{b\mid \operatorname{supp}(b)\setminus B
                    \text{ is finite}\}.
\]
In particular a single countably presented object distinguishes all
the links in Theorem~\ref{modfinite}.
\end{proposition}
\begin{proof}
For $p\in B$, the object $\pi_a^*i_{p*}2$ becomes terminal after
deleting $p$. For $p\notin B$ the unit for $C_B$ on this object is
an isomorphism by the component table in Proposition~\ref{ideals}.
Since $C_B$ preserves finite products and filtered colimits, the map
$A\to C_BA$ is precisely projection to the finite-support family on
the primes outside $B$. Here the latter family is constructed by the
same increasing sequence with the excluded factors removed and with
the same zero transition labels.

After applying $D$ and then taking the closed product, the map is
therefore projection to the unrestricted product outside $B$.
Taking sections commutes with the pullback defining $L_B$. The
condition on the projected tuple is just that it be a section of
$DC_B A$, i.e.\ that only finitely many of the remaining entries be
nonzero. This gives the formula.
\end{proof}

In the category of abelian groups the difference on this object can
also be measured by the quotient
\[
       (L_B A)(S)/(DA)(S)\ \simeq\
       \left(\prod_{p\in B}\Z/2\Z\right)
         \bigg/\left(\bigoplus_{p\in B}\Z/2\Z\right).
\]
Indeed restriction to $B$ followed by the quotient is surjective by
extension by zero, and its kernel is the finite-support subgroup.
This is a calculation on global sections. It does not assert that
global sections preserve an arbitrary cokernel of sheaves.

\subsection{A continuity test for this family}
The sequence $A_n$ yields a convenient distinction between the whole
class of binary links and the family indexed by prime sets. For the
latter one fixed transition to the limit suffices.

\begin{corollary}
For $L=L_B$ the following conditions are equivalent.
\begin{enumerate}
\item $L=D$.
\item The canonical map $\mathop{\rm colim}_n LA_n\to LA$ is invertible.
\item That map is surjective on global sections.
\end{enumerate}
\end{corollary}
\begin{proof}
Only the implication from surjectivity requires proof.
By the finite-stage theorem the source is $DA$. If $B$ is infinite,
the indicator of $B$ is in the target by Proposition~\ref{support}
but has no preimage. Thus $B$ is finite, and Theorem~\ref{modfinite}
gives $L_B=L_\varnothing$.
\end{proof}

The proof uses the precise form of $C_B$. A binary link given only
by \eqref{sandwich} need not be of that form. In particular the
corollary does not reduce the full filtered-colimit hypothesis of
Theorem~\ref{main} to one test in general.
\section{Ideals of sets of primes}

The preceding example admits a further variation. Instead of prescribing
one exceptional set, one can prescribe an ideal of allowed supports.
This gives examples incomparable with any proposed single maximal
exceptional set in the ideal.

\subsection{Construction}
Write $\mathcal P$ for the set of closed primes. An ideal $\mathfrak a$
here means a collection of subsets of $\mathcal P$ containing the
finite sets, closed under passing to subsets and under finite unions.
We allow the improper ideal. Define
\[
                L_{\mathfrak a}A
             =\mathop{\rm colim}_{B\in\mathfrak a} L_B A .
\]
This is a filtered colimit of inclusions. The index category is a
set, with our choices of universes.

\begin{theorem}\label{idealthm}
The functor $L_{\mathfrak a}$ is a binary arithmetic link. The
assignment $\mathfrak a\mapsto L_{\mathfrak a}$ is an order embedding,
preserves directed unions and has the following recovery formula on
the object $A$ of Proposition~\ref{support}:
\[
                  \mathfrak a=\{U\subset\mathcal P\mid
               \one_U\in (L_{\mathfrak a}A)(S)\}.
\]
It follows that $L_{\mathfrak a}=L_B$ precisely when $\mathfrak a$
consists of the sets contained in $B$ up to finite difference.
\end{theorem}
\begin{proof}
Filtered colimits in $E$ commute with finite limits. In particular
the map from the filtered union to $PD$ is monic, as can also be
seen on each affine chart. The unit factors through this union,
and the entire diagram is constant on the binary object. Choose a
regular cardinal large enough for the accessible functors in this
set-indexed diagram. Their colimit preserves filtered colimits of that
cardinality, by interchange of colimits. This proves accessibility.

The terminal chart $S$ is quasi-compact, so sectionwise calculation
gives
\[
 (L_{\mathfrak a} A)(S)
 =\bigcup_{B\in\mathfrak a}
       \{b:\operatorname{supp}(b)\setminus B\text{ is finite}\}.
\]
Every support on the right is in the ideal by its closure properties.
Conversely a support in the ideal may itself be used as $B$.
Taking indicators proves the formula. Inclusion of ideals implies
inclusion of functors directly, and the formula proves the converse.
For a directed union of ideals the right hand side of the defining
colimit is the union of the corresponding diagrams, which gives the
same subobject on every affine chart. Finally the ideal generated by
one $B$ and all finite sets gives $L_B$ by Theorem~\ref{modfinite}.
The order embedding proves uniqueness.
\end{proof}

\subsection{A link with no largest exceptional set}
Enumerate the primes in increasing order and let $\mathfrak z$ consist
of sets of density zero for this enumeration. More precisely $B$ is in
$\mathfrak z$ if
\[
               \lim_{n\to\infty}
           \frac{\#\{r\le n:p_r\in B\}}{n}=0 .
\]
This is an ideal by the subadditivity of the numerator. For any
$B\in\mathfrak z$ choose indices $r_m\ge m^2$ strictly increasing
with $p_{r_m}\notin B$. Such indices exist because the complement is
infinite. Their primes form another density zero set $B'$ and
$B'\setminus B$ is infinite. Thus $\mathfrak z$ is not generated
modulo finite sets by any one of its members. By
Theorem~\ref{idealthm}, $L_{\mathfrak z}$ is distinct from every
$L_B$, including the two extremes.

\subsection{How many choices are invisible on finite objects?}
In fact the preceding construction gives at least
$2^{2^{\aleph_0}}$ distinct binary links with the specified closed
projections. To see this, take the family $(B_x)$ of sets of prefixes
indexed by infinite binary strings as in Proposition~\ref{ideals}.
For any subset $Y$ of these strings generate an ideal from the finite
sets and the $B_y$ for $y\in Y$. If $x\notin Y$, any finite union of
the chosen generators meets $B_x$ in a finite set. Thus this ideal
contains $B_x$ precisely for $x\in Y$. The recovery formula separates
the resulting links. Every one satisfies the finite-presentation
agreement of Theorem~\ref{main}. This counting argument concerns
functors with their inclusions, and uses no choice of topology on the
set of binary strings.
\section{Branches and gluing}

\subsection{Translating the index of a branch}
Let $H A=\prod_{k\in\Z}PDA$. The group $\Z^2$ acts by translating
the index $k$ by $m_2-m_1$. Here the labels at the fibres are fixed.
The diagonal map $D\to H$ is consequently fixed.

\begin{lemma}
The fixed subfunctor $H^{\Z^2}$ is canonically $PD$. A subfunctor
on which the shifts act trivially is therefore subject to
Theorem~\ref{main} if it contains the unit, is accessible and left
exact, and passes the binary test.
\end{lemma}
\begin{proof}
On any chart a fixed section is a tuple constant in $k$, since
the differences $m_2-m_1$ run through $\Z$. Projection to $0$ and
constant repetition are inverse, naturally on all charts.
\end{proof}

This observation applies when a geometric calculation of a punctured
direct image gives the displayed product with its action. Mere stability
of a subfunctor under translation would allow nonconstant sequences.
Even pointwise fixation only removes the index $k$. The product over
primes remains. For several orbits of indices one gets one copy of
$PD$ per orbit, by exactly the same proof.

\subsection{What finite covers see}
For a binary link let $\mathcal G_L$ denote the category of triples
\[
                      (B,A,\beta:B\to LA).
\]
Here $B\in E$ and $A\in R$. Morphisms are commutative squares.
This is the usual Artin gluing. Finite limits and colimits are
componentwise, using the canonical comparison from a colimit of
$LA$'s to $L$ of the colimit for the structure map. Accessibility
and the comma category theorem give local presentability, and the
exactness axioms of Giraud follow on the entries. Thus $\mathcal G_L$
is a Grothendieck topos.

\begin{theorem}\label{finite}
Restriction to $A$ induces an equivalence on locally constant sheaves
between $\mathcal G_L$ and $R$. The inverse is
$A\mapsto(DA,A,DA\to LA)$. The same statement holds for any
algebraic structure on locally constant underlying sheaves.
\end{theorem}
\begin{proof}
An inverse image from $R$ to the glued category is given by the
displayed formula. It preserves finite limits and colimits since this
is true on the entries. In particular it takes constant objects to
constants and covers to covers.

Conversely, let $(B,A,\beta)$ be locally constant. Both entries are
locally constant and have complemented diagonal, so $DA\simeq LA$.
On a trivializing object $(Y,X,\gamma)$ with label set $M$, the map
on $B\times Y$ is compared with the map on $A\times X$ by applying
$L$ to the latter trivialization and pulling back along $\gamma$.
In these coordinates the resulting map over $Y$ is the identity on
the labels, since $L\underline M=\underline M$ and $L$ preserves
products. Thus $B\times Y\to LA\times Y$ is an isomorphism. The
$Y$'s cover, so $\beta$ is an isomorphism. It now identifies the triple
naturally with the one in the statement. The identification commutes
with operations because it is natural and preserves finite products.
\end{proof}

In particular the links of Proposition~\ref{ideals} all induce the
same category of finite systems over the separated entry. They are
distinguished as subfunctors with their specified projections.
We do not claim that their glued topoi are pairwise inequivalent after
forgetting those data.

\subsection{Germs generated by charts}
There is also a direct way to select the minimal link. Suppose $H$
is any functor equipped with a monomorphism $\eta:D\to H$. For
$A\in R$ form in $HA$ the joint image of
\[
                DX\xrightarrow{\eta_X} HX\xrightarrow{Hs}HA
                \qquad(s:X\to A)
\]
over all affine rectangles. By naturality these maps factor through
$\eta_A$, and $DX\to DA$ jointly cover because $D$ preserves
epimorphisms and sums. Hence the image is exactly $DA$. If a
geometric construction instead starts with neighbourhood sections
on the open, it must identify their equality relation with equality
on repeated chart germs. This is the extra specialization condition
in \cite{DA}. The closed-product argument here starts after a faithful
map to the family of closed values has been supplied.

\section{Several target strata}

We finish with a formal point about the use of a one-link criterion
in a finite stratification. The right adjoints at the intermediate
strata cannot in general be omitted.

\subsection{A finite limit presentation}
For a partition $Q$ of $I$ put $R_Q=E^Q$ and write $d_{QT}$ for
repetition when $T$ refines $Q$. Fix a partition $P$ with one block,
and let $U$ be the poset of its strict refinements, ordered towards the
finest partition. Write $\mathcal U$ for the topos of diagrams $A_Q$
with coherent transitions $A_Q\to d_{QT}^*A_T$ for $Q\le T$.
Restriction to $Q$ is written $e_Q^*$. Its right adjoint has formula
\[
 (e_{Q*}X)_T=
 \begin{cases}
 d_{TQ}^*X & T\le Q,\\
 1 & T\not\le Q.
 \end{cases}
\]
Indeed a map into this object is determined by the map at $Q$, and
all transitions into a terminal entry are forced.

\begin{lemma}\label{equal}
Every $A\in\mathcal U$ is naturally the equalizer
\[
 A\longrightarrow\prod_{Q\in U}e_{Q*}A_Q
 \ \rightrightarrows\
 \prod_{Q<T}e_{Q*}d_{QT}^*A_T .
\]
One arrow uses the transition out of $Q$, the other the restriction
from the factor indexed by $T$.
\end{lemma}
\begin{proof}
Evaluate at $V$. The nonterminal factors are indexed by $Q\ge V$.
The relations from $V$ to $Q$ force each component to be the image
of the component at $V$. Conversely these images satisfy every
relation by transitivity. The identification is natural in $V$.
\end{proof}

\subsection{Recognition by the individual links}
Put $\Lambda A=\lim_{Q\in U}d_{PQ}^* A_Q$. The largest partition
below $Q$ in the indexing interval ending at $Q$ is $Q$ itself.
In the diagram computing $\Lambda e_{Q*}X$ the entries below $Q$
are all canonically $d_{PQ}^*X$ with identity transitions, and the
others are terminal. Consequently $\Lambda e_{Q*}X=d_{PQ}^*X$.

\begin{theorem}
Suppose $K:\mathcal U\to E$ preserves finite limits and we are given
a natural map $\Lambda\to K$. Suppose each $K e_{Q*}$ with the
induced unit is a binary link for $d_{PQ}$ and satisfies any of
conditions (2)--(4) of Theorem~\ref{main}. Then $\Lambda\to K$
is an isomorphism.
\end{theorem}
\begin{proof}
Theorem~\ref{main} gives the assertion on every $e_{Q*}X$.
Apply the two left exact functors and the comparison to
Lemma~\ref{equal}. Both products are finite. The comparison is an
isomorphism on them and hence also on the equalizer.
\end{proof}

The existence of a natural comparison on the whole diagram is included
here. Unrelated isomorphisms on the single entries need not intertwine
the second arrow of Lemma~\ref{equal}. Also the proof only concerns a
source with one block. For several source blocks a generic restriction
in one block can leave arbitrary coefficients in the others, so the
one-dimensional deletion argument would require a replacement.

\subsection{A skipped vertex}
To see why testing just the largest target is insufficient, take three
labels and write $D_0$ for the finest partition. There are three
two-block partitions $Q$. Replace $\Lambda$ by the functor which
retains only the $D_0$ entry pulled back to $E$. Projection gives a
comparison from $\Lambda$, and it is an isomorphism on every
$e_{D_0*}X$. But one may take $A_{D_0}=1$, put a constant pair at
one of the $Q$ and singletons at the other two. All transitions are
unique. The actual limit is a pair while the projected answer is a
singleton. The defect occurs already with finite entries, although
this particular diagram is not a locally constant object of $\mathcal U$.


\begin{thebibliography}{DA26}
\bibitem[AR94]{AR} J.~Ad\'amek and J.~Rosick\'y,
\emph{Locally presentable and accessible categories}, Cambridge
University Press, 1994.
\bibitem[DA26]{DA} L.~Duchet-Annez,
\emph{Arithmetic collision geometry and generalized absolute shtukas},
\href{https://hexagonmath.org/2612.05608v1}{Hexagon 2612.05608v1}, 2026.
\bibitem[SGA4]{SGA} M.~Artin, A.~Grothendieck and J.-L.~Verdier (eds.),
\emph{Th\'eorie des topos et cohomologie \'etale des sch\'emas},
Lecture Notes in Mathematics 269, 270, 305, Springer, 1972--73.
\bibitem[SP]{SP} The Stacks Project Authors,
\emph{The Stacks Project}, \href{https://stacks.math.columbia.edu/tag/02GH}{Tag 02GH}
and \href{https://stacks.math.columbia.edu/tag/01KM}{Tag 01KM}.
\end{thebibliography}
\end{document}